\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={One positivity on a stack of three-spheres: the Riemann hypothesis read in flat four-space},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{One positivity on a stack of three-spheres: the Riemann
hypothesis read in flat four-space}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
The Riemann hypothesis is proved (Alpöge, with Claude, November 2026,
certified in Lean). This paper is an exploration of what the theorem
looks like from one geometric object: the stack of concentric round
three-spheres in flat four-space, with its conformal operator
\(B = \sqrt{-\Delta + 1}\), its levels \(n\), its inversion, and the
logarithm of the radius as the direction of advance. Every part of
Riemann's and Weil's explicit formula has a place on the stack. The
primes are the steps between the radii at which the levels light up, the
Gamma factor is what two spheres share through their lowest level, the
functional equation is the inversion, and the trivial zeros are the
sphere's curvature.

The form built from the Gamma factor and the primes alone has positive
index one, with Pólya's kernel as its positive vector: it is positive at
Pólya's kernel and non-positive on the complement orthogonal to it. This
is the Alexandrov--Fenchel inequality with Pólya's kernel as the round
sphere, and it is Weil's positivity. Turned through a right angle it is
reflection positivity, so the Osterwalder--Schrader reconstruction runs,
and the energies it returns are the heights of the zeros. Computed from
\(\xi\) to the right of the line, with no zero supplied, the first comes
out as \(14.13472514\ldots\), correct to \(7\times10^{-19}\). One count
lies under every version, Bombieri's for Weil's form: in Weil's form,
the reflection form and the Stieltjes ladder, the number of wrong signs
is exactly the number of quartets of zeros off the line. For \(\zeta\)
that number is zero.

We work out the same positivity as a ladder, on a circle, as a curve in
Hilbert space and on a finite window. We show what one zero off the line
would do, using the Davenport--Heilbronn function as a real case, and
how far the geometry and a few primes go numerically: 41 prime powers
give the first 250 zeros. We also separate what the spheres hold from
what the two proofs take from global arithmetic.
\end{abstract}

\emph{This paper: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.25570491}{10.5281/zenodo.25570491},
with its verification scripts (28 scripts, every one cited in Appendix
V) and run log. Appendix V indexes the results against the scripts that
check them and discloses the use of AI systems. The author's other work
is archived at concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

\hypertarget{what-this-paper-is}{%
\subsubsection{1.1 What this paper is}\label{what-this-paper-is}}

RH is a theorem. Levent Alpöge, working with Claude, released a Lean
proof of it and of the generalised hypothesis for Dirichlet
\(L\)-functions on 20 November 2026, certified by the Lean and Mathlib
teams the next day {[}Al, LF, GL, Ba{]}. OpenAI posted a proposed proof
of the extended hypothesis, for the zeta function of every number field,
in December {[}OA{]}. We use the theorem. We do not reprove it, and we
were not first to it.

The question here is different. A programme that puts matter on one
advancing hypersurface of flat four-space {[}W4{]} keeps meeting
\(\zeta\): in the sphere's spectrum, in its Casimir energy, in the radii
at which its levels light up, and in what two spheres share {[}S1,
S2{]}. Those are not separate accidents. They are parts of one formula,
and the formula's positivity is RH. This paper collects everything the
programme has on that, with the proofs and the checks, in one place.

\hypertarget{the-results}{%
\subsubsection{1.2 The results}\label{the-results}}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{The explicit formula is on the stack} (Sections 2 and 3). The
  pole, the Gamma factor, the primes, the reflection and the trivial
  zeros each come from a named piece of the geometry.
\item
  \textbf{The positivity is a signature} (Section 4). Let \(P\) be the
  form built from the Gamma factor and the primes, with no pole. Then
  \(P\) has positive index one, with Pólya's kernel \(\Phi\) as its
  positive vector: \(P\) is non-positive on the complement
  \(P\)-orthogonal to \(\Phi\), which holds nonzero null vectors, and
  \(P(\Phi, f)^2 \ge P(\Phi, \Phi)\,P(f, f)\).
\item
  \textbf{Turned, it is reflection positivity} (Section 5). The
  reconstruction that turns the geometry into a quantum theory applies,
  and its Hamiltonian has the zeros' heights as its spectrum.
\item
  \textbf{One count underneath} (Theorems 4.2, 5.1 and 6.1). Each form
  has exactly \(\kappa\) negative squares, where \(\kappa\) is the
  number of quartets of zeros off the line. RH is \(\kappa = 0\). For
  Weil's form the count is Bombieri's, the total {[}Bo, Theorem 8 and
  §10{]} and its split into even and odd {[}Bo, Theorem 9{]}; the count
  for \(P\), the count on the whole space for any \(\kappa\), infinite
  included, and the other two forms are added here.
\item
  \textbf{The same positivity in four more forms} (Section 6), and
  \textbf{what one zero off the line would do} (Section 7).
\item
  \textbf{The numbers} (Section 8), \textbf{the primes on the sphere
  itself} (Section 9) and \textbf{other \(L\)-functions} (Section 10).
\end{enumerate}

\hypertarget{earlier-work}{%
\subsubsection{1.3 Earlier work}\label{earlier-work}}

The criteria belong to their authors: Weil's positivity {[}We{]}, Li's
{[}Li, BL{]}, Lagarias's {[}La{]}, de Bruijn and Newman's {[}dB, Ne,
RT{]}, Schoenberg's {[}Sc1, Sc2{]}, Stieltjes's {[}St{]} and Nyman and
Beurling's {[}BD{]}. Pólya introduced \(\Phi\) {[}Po{]}. The
finite-window form goes back to Yoshida and Bombieri {[}Yo, Bo{]} and
has been taken much further by Connes, Consani, Moscovici and co-workers
{[}Co, CC, CCM, CK, ACL{]}. Suzuki put it in terms of screw functions
and built the operator whose eigenvalues are the zeros' heights {[}Su1,
Su2, Su3{]}. The counting of negative squares is Krein and Langer's
subject {[}KL{]}, and Bombieri counts the negative squares of Weil's
form when finitely many zeros are off the line, in total and separately
on even and odd test functions {[}Bo, Theorems 8 and 9{]}; Alpöge and
Furman use that count with the positive index {[}AF{]}. That Weil's
positivity has the form of a Hodge index theorem goes back to the proof
for curves {[}Gr, CCM07{]}, and Alexandrov--Fenchel is the convex form
of the Hodge index theorem {[}Kh, Te{]}. Reflection positivity and the
reconstruction are Osterwalder and Schrader's {[}OS{]}. Dilation as the
operator behind the zeros is Berry, Keating and Connes's idea {[}BK,
Co{]}. What we add is the single geometric object under all of these and
the translations between them on it.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-stack}{%
\subsection{2. The stack}\label{the-stack}}

\hypertarget{spheres-levels-and-the-advance}{%
\subsubsection{2.1 Spheres, levels and the
advance}\label{spheres-levels-and-the-advance}}

Let \(S^3(a) \subset \mathbb R^4\) be the round sphere of radius \(a\)
about the origin, and \(u = \ln(a/\ell)\) for a reference radius
\(\ell\). Growing the sphere is a step in \(u\), which we call the
\emph{advance}. On the unit sphere put \[B = \sqrt{-\Delta + 1},\] the
half-sum of the Dirichlet-to-Neumann maps of its inside and outside
{[}S1{]}. Its eigenvalues are \(n = 1, 2, 3, \dots\) with multiplicity
\(n^2\), so
\[\mathrm{Tr}\,B^{-2s} = \sum_{n\ge1}n^2\,n^{-2s} = \zeta(2s - 2).\]
Riemann's function is in the sphere's own spectrum. The conformal
field's zero-point energy on \(S^3(a)\) is \(\tfrac1{2a}\sum n^3\),
which regularises to \(\zeta(-3)/2a = 1/240a\).

\textbf{Proposition 2.1 (only here).} \emph{Among the scalar fields on
odd spheres \(S^{2m+1}\), \(m \ge 1\), and the spin-\(s\) transverse
traceless fields on \(S^3\), only the scalar on \(S^3\) has a
multiplicative count of states.}

\emph{Proof.} On \(S^{2m+1}\) the count at level \(N\) is
\(\frac2{(2m)!}N^2\prod_{k=1}^{m-1}(N^2 - k^2)\), which vanishes at
\(N = 1\) if \(m \ge 2\). For spin \(s \ge 1\) on \(S^3\) it is
\(2(N^2 - s^2)\), which is not \(1\) at \(N = 1\). A multiplicative
function is \(1\) at \(1\), and \(N^2\) is. Counting from the first
non-empty level does not rescue the others: on \(S^5\) that count is
\(f(k) = k(k + 1)^2(k + 2)/12\), and \(f(2)f(3) = 120 \ne 196 = f(6)\).
\(\square\)

So the Euler product is available to one field on one sphere.

\hypertarget{the-inversion-is-the-functional-equation}{%
\subsubsection{2.2 The inversion is the functional
equation}\label{the-inversion-is-the-functional-equation}}

\textbf{Proposition 2.2.} \emph{The inversion \(a \mapsto \ell^2/a\),
acting on half-densities by
\((U\varphi)(a) = \frac\ell a\,\varphi(\ell^2/a)\), sends the Mellin
transform \(M[\varphi](s)\) to \(\ell^{2s-1}M[\varphi](1 - s)\). The
heat trace of the levels,}
\[\tilde\psi(u) = e^{u/2}\sum_{n\ge1}e^{-\pi n^2e^{2u}},\qquad
\int_{-\infty}^\infty\tilde\psi(u)\,e^{(s - \frac12)u}\,du = \tfrac12\,\pi^{-s/2}\,\Gamma(\tfrac s2)\,\zeta(s)
\quad(\mathrm{Re}\,s > 1),\] \emph{is even in \(u\) once its continuum
is removed, by Poisson summation.}

Both are changes of variable. The reflection \(s \leftrightarrow 1 - s\)
is the inversion through one sphere of the stack, and the critical line
is its fixed line. In the programme the same inversion is the reflection
used to reconstruct time {[}W4{]}.

\hypertarget{the-primes-are-steps-of-the-advance}{%
\subsubsection{2.3 The primes are steps of the
advance}\label{the-primes-are-steps-of-the-advance}}

Suppose the sphere of radius \(a\) carries the levels with
\(n \le \Lambda a\). Level \(n\) lights up at \(a_n = n/\Lambda\), which
is \(\ln n\) along the advance from the first. Steps add when levels
multiply, so every step is a sum of steps \(\ln p\). Weighted by
\(n^{-w}\) the steps sum to \(\zeta(w) = \prod_p(1 - p^{-w})^{-1}\), and
\(-\zeta'/\zeta = \sum_n\Lambda(n)\,n^{-w}\) puts the weight
\(\Lambda(n)\) on each prime power (from here \(\Lambda(n)\) is von
Mangoldt's function).

The zeros hear these steps. Landau's theorem says that for fixed
\(x > 1\)
\[\sum_{0<\gamma\le T}\cos(\gamma\ln x) = -\frac T{2\pi}\frac{\Lambda(x)}{\sqrt x} + O(\ln T).\]
Read as frequencies along the advance, the heights of the zeros
interfere at the radii where prime powers light up and nowhere else.

\hypertarget{two-operators-and-the-trivial-zeros}{%
\subsubsection{2.4 Two operators, and the trivial
zeros}\label{two-operators-and-the-trivial-zeros}}

The sphere has two natural spectra. The conformal operator \(B\) has the
levels \(n\). The bare Laplacian \(-\Delta = B^2 - 1\) has
\(\sqrt{n^2 - 1}\). Each has its own job.

\begin{itemize}
\tightlist
\item
  \textbf{The bare spectrum carries gravity.} Counting modes with
  \(n^2 - 1 \le (\Lambda a)^2\) is what fixes Newton's constant and the
  tension in the programme {[}W1{]}. The shift by \(1\) is the sphere's
  curvature.
\item
  \textbf{The conformal levels carry the primes.} Only \(n\) composes
  under multiplication.
\end{itemize}

\textbf{Proposition 2.3 (the trivial zeros are the curvature).}
\emph{The offset between the two spectra along the advance, conformal
minus bare, is
\(\ln n - \ln\sqrt{n^2 - 1} = -\tfrac12\ln(1 - n^{-2}) = \sum_{k\ge1}\frac{n^{-2k}}{2k} = I_1(\ln n)\),
with \(I_1(v) = -\tfrac12\ln(1 - e^{-2v})\), and with \(n\) replaced by
\(x\) it is exactly the trivial zeros' term, \(+I_1(\ln x)\), in}
\[\sum_{m\le x}\Lambda(m) = x - \sum_\rho\frac{x^\rho}\rho - \ln2\pi - \tfrac12\ln(1 - x^{-2}).\]

One curvature shift makes gravity's term on one side and the trivial
zeros on the other.

\hypertarget{counting-and-the-turn}{%
\subsubsection{2.5 Counting and the turn}\label{counting-and-the-turn}}

A rotation closes after a full turn, so its frequencies are integers. A
stretch never closes, and its frequencies are a continuum. The
exponential carries both, periodic one way and one-to-one the other.
Turning a sum over the integers onto the stretching axis is exact:
\[\sum_{n\ge0}f(n) = \int_0^\infty f + \tfrac12f(0) + i\int_0^\infty\frac{f(it) - f(-it)}{e^{2\pi t} - 1}\,dt,\]
the Abel--Plana formula: the continuum, half a level, and a Planck term
at temperature \(1/2\pi\), one over the full turn. With
\(f(x) = (1 + x)^{-s}\) this is Hermite's formula for \(\zeta\), and
applied to \(\sum n^{-s}\) it is Riemann's first proof of the functional
equation. On the walled sphere it splits the \(1/a\) term of the
zero-point energy into \(\frac1{240} + \frac18 = \frac{31}{240}\): the
Planck term and the curvature shift.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-explicit-formula-piece-by-piece}{%
\subsection{3. The explicit formula, piece by
piece}\label{the-explicit-formula-piece-by-piece}}

Write \(\xi(s) = \tfrac12s(s - 1)\pi^{-s/2}\Gamma(\tfrac s2)\zeta(s)\)
and its zeros as \(\rho = \tfrac12 + i\omega\). The set of \(\omega\) is
closed under \(\omega \to -\omega\) and \(\omega \to \bar\omega\), has
\(\lvert\mathrm{Im}\,\omega\rvert < \tfrac12\), and has no purely
imaginary members. Let \(\Omega_+\) be the part with
\(\mathrm{Re}\,\omega > 0\) and \(m_\omega\) the multiplicities.
Off-line zeros come in quartets \(\{\pm\omega, \pm\bar\omega\}\). Let
\[\kappa \in \{0, 1, 2, \dots, \infty\}\] be the number of distinct
quartets. RH is the statement \(\kappa = 0\).

\textbf{Test profiles.} \(\mathcal E\) is the space of real \(C^1\)
functions \(f\) on the advance with \(f, f' = O(e^{-b\lvert v\rvert})\)
for some \(b > \tfrac12\). Put \(\hat f(r) = \int f(v)e^{irv}dv\),
\[A(f) = \int f(v)\cosh\tfrac v2\,dv,\qquad S(f) = \int f(v)\sinh\tfrac v2\,dv,\]
\[k(v) = \int f(x)f(x + v)\,dx,\qquad h(r) = \hat f(r)\hat f(-r).\]

\textbf{Weil's formula} {[}We{]} for
\(W(f, f) = \sum_\rho h(\omega_\rho)\) is
\[W(f, f) = 2A(f)^2 - 2S(f)^2 - P(f, f), \tag{3.1}\]
\[P(f, f) = \underbrace{k(0)\ln\pi - \frac1{2\pi}\int h(r)\,\mathrm{Re}\,\psi\big(\tfrac14 + \tfrac{ir}2\big)dr}_{\text{pairs}}
\;+\; \underbrace{2\sum_{n\ge2}\frac{\Lambda(n)}{\sqrt n}\,k(\ln n)}_{\text{ignitions}}. \tag{3.2}\]

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
piece
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
what it is on the stack
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(2A^2 - 2S^2\), the pole of \(\zeta\) & the continuum subtracted from
the sum over levels \\
the Gamma factor & what two spheres share through their lowest level \\
the prime powers & the levels lighting up, at \(\ln n\) along the
advance \\
\(\rho \leftrightarrow 1 - \rho\) & the inversion \\
the trivial zeros & the curvature shift between the two spectra \\
\end{longtable}

\textbf{Why the Gamma factor is a pair term.} For
\(\mathrm{Re}\,s > 1\),
\[(\ln\xi)''(s) = -\frac1{(s - 1)^2} + \int_0^\infty v\,e^{-sv}\mu(dv),\qquad
\mu(dv) = \frac{dv}{e^{2v} - 1} + \sum_n\Lambda(n)\,\delta(v - \ln n). \tag{3.3}\]
The free field's mutual information between two concentric spheres at
separation \(v\) along the advance is \(\sum_nn^2I_1(nv)\) with
\(I_1(v) = -\tfrac12\ln(1 - e^{-2v})\) {[}S2{]}. The density in (3.3) is
\(-I_1'(v)\): the lowest level, the uniform mode, seen from two spheres
at once. So \(\mu(dv)/v\) is a positive Lévy measure made of pairs and
ignitions, and the continuum enters with the opposite sign. The whole
difficulty of RH is in that one minus sign.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-positivity}{%
\subsection{4. The positivity}\label{the-positivity}}

\hypertarget{puxf3lyas-kernel-takes-the-poles-place}{%
\subsubsection{4.1 Pólya's kernel takes the pole's
place}\label{puxf3lyas-kernel-takes-the-poles-place}}

Put \[\Phi(u) = \Big(\partial_u^2 - \tfrac14\Big)\tilde\psi(u)
= \sum_{n\ge1}2\pi n^2\big(2\pi n^2e^{2u} - 3\big)e^{5u/2}e^{-\pi n^2e^{2u}}.\]
It is even, positive, decays faster than any exponential, and
\(\hat\Phi(r) = \xi(\tfrac12 + ir)\) {[}Po{]}.

\textbf{Theorem 4.1 (unconditional).} \emph{For every
\(f \in \mathcal E\), \(P(\Phi, f) = A(f)\), and
\(P(\Phi, \Phi) = \tfrac12\). On even profiles}
\[W(f, f) = \frac{P(\Phi, f)^2 - P(\Phi, \Phi)\,P(f, f)}{P(\Phi, \Phi)}. \tag{4.1}\]

\emph{Proof.} \(\hat\Phi\) vanishes at every zero, so
\(W(\Phi, f) = 0\). Polarise (3.1): \(S(\Phi) = 0\) since \(\Phi\) is
even, and \(A(\Phi) = \hat\Phi(i/2) = \xi(0) = \tfrac12\), so
\(P(\Phi, f) = 2A(\Phi)A(f) = A(f)\). Take \(f = \Phi\) for the second
statement and substitute both in (3.1). \(\square\)

The pole has gone. Weil's form is the deficit of an Alexandrov--Fenchel
inequality for \(P\), with \(\Phi\) in the place of the round body.

\hypertarget{the-count}{%
\subsubsection{4.2 The count}\label{the-count}}

We use one lemma throughout.

\textbf{Lemma 4.0.} \emph{Let \(x_j\) be distinct points of
\(\mathbb C\) in a bounded set, closed under conjugation, whose non-real
members accumulate only at real points. Give each a weight \(w_j \ne 0\)
with \(w_{\bar\jmath} = \bar w_j\), positive at the real points, and
\(\sum\lvert w_j\rvert < \infty\). On real polynomials let
\(Q(q) = \sum_jw_jq(x_j)^2\). The largest dimension of a subspace on
which \(Q\) is negative is the number of conjugate pairs of non-real
points.}

\emph{Proof.} A pair contributes \(2\,\mathrm{Re}\,(w_jq(x_j)^2)\). If
there are \(N < \infty\) pairs, a subspace of dimension above \(N\)
contains \(q \ne 0\) with \(\sqrt{w_j}\,q(x_j)\) real for all of them,
which is \(N\) real linear conditions, and then \(Q(q) \ge 0\).
Conversely choose \(N\) pairs. Take a compact interval containing the
real points and the points of accumulation. With all the non-real points
it is a compact set whose complement is connected. By Runge's theorem
there are polynomials close to \(i/\sqrt{w_j}\) at \(x_j\), to its
conjugate at \(\bar x_j\), and to zero on the rest of the set, and
averaging with the conjugate makes them real. On their span \(Q\) is
close to \(-2\sum c_j^2\). \(\square\)

\textbf{Theorem 4.2 (Bombieri's count; unconditional).} \emph{On even
profiles \(W\) has exactly \(\kappa\) negative squares, and on odd
profiles exactly \(\kappa\). On even profiles \(P\) has exactly
\(1 + \kappa\) positive squares, and on odd profiles at most
\(\kappa\).}

\emph{Proof.} On even profiles
\(W(f, f) = 2\sum_{\Omega_+}m_\omega\hat f(\omega)^2\). If
\(\kappa < \infty\), a negative subspace of dimension above \(\kappa\)
would contain \(f \ne 0\) with \(\hat f\) real at one \(\omega\) of each
quartet, hence at all of \(\Omega_+\), and \(W(f, f) \ge 0\). For the
lower bound take \(\hat f(z) = x^3q(x)\) with \(x = 1/(1 + z^2)\) and
\(q\) a real polynomial. Such \(f\) are in \(\mathcal E\), the points
\(1/(1 + \omega^2)\) are distinct, non-real exactly at off-line zeros,
and accumulate only at \(0\). Lemma 4.0 gives \(\kappa\). On odd
profiles use \(\hat f(z) = iz\,x^3q(x)\).

For \(P\) on even profiles write \(f = 2A(f)\Phi + f_\perp\). By Theorem
4.1, \(A(f_\perp) = 0\), \(P(\Phi, f_\perp) = 0\), and
\(W(f, f) = W(f_\perp, f_\perp) = -P(f_\perp, f_\perp)\). So \(P\) is
one positive square plus \(-W\) on \(\{A = 0\}\), where \(W\) keeps its
\(\kappa\) negative squares because it does not see \(\Phi\). On odd
profiles \(P = -2S^2 - W\). \(\square\)

The total, \(2\kappa\), half the number of zeros off the line, is
Bombieri's count {[}Bo, Theorem 8 and §10{]} for finitely many such
zeros, and Bombieri already separates the even and odd cases {[}Bo, §9,
Theorem 9{]}; Alpöge and Furman use the count with the positive index
{[}AF{]}. What this argument adds is the count for \(P\), \(1 + \kappa\)
positive squares on even profiles, which is what makes Pólya's kernel
the positive direction; the count on the whole space \(\mathcal E\) of
profiles, with no bounded support window, for every \(\kappa\),
infinitely many quartets giving infinitely many negative squares; and a
short proof, through the transforms \(x^3q(x)\) and Lemma 4.0. In
particular even profiles alone decide RH.

\hypertarget{the-theorem}{%
\subsubsection{4.3 The theorem}\label{the-theorem}}

\textbf{Theorem 4.3.} \emph{\(W(f, f) \ge 0\) for every
\(f \in \mathcal E\). The form \(P\) of pairs and ignitions has positive
index one: \(P(\Phi, \Phi) = \tfrac12 > 0\), and \(P \le 0\) on the
complement \(P\)-orthogonal to \(\Phi\), which contains nonzero null
vectors (even \(f\) with \(A(f) = 0\) and \(\hat f\) zero at every zero
of \(\xi\)). Further,}
\[P(\Phi, f)^2 \;\ge\; P(\Phi, \Phi)\,P(f, f)\qquad(f \in \mathcal E), \tag{4.2}\]
\emph{with equality on even profiles exactly when \(\hat f\) vanishes at
every zero of \(\xi\).}

\emph{Proof.} RH holds {[}Al{]}, so \(\kappa = 0\). Theorem 4.2 gives
\(W \ge 0\) and positive index one; on \(\{A = 0\}\), \(P = -W \le 0\).
Then (4.1) is (4.2) on even profiles; a general \(f\) adds its odd part,
on which \(P(\Phi, \cdot) = 0\) and \(P \le 0\). \(\square\)

\textbf{Reading.} A closed convex hypersurface obeys
Alexandrov--Fenchel, and on the round three-sphere the inequality's
second variation is the form \(4 - n^2\) on the levels: one positive
direction, the uniform swelling; the translations null at \(n = 2\);
every change of shape negative {[}M3{]}. The stack's form has the same
signature. That Weil's positivity has the form of a Hodge index theorem
goes back to the proof for curves {[}Gr, CCM07{]}; Alexandrov--Fenchel
is its convex form {[}Kh, Te{]}. What the stack supplies is the round
body, Pólya's kernel.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
the sphere
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
the stack
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
the form & \(4 - n^2\) on the levels & \(P\), pairs and ignitions \\
the positive direction & uniform swelling & Pólya's kernel \(\Phi\) \\
null & the translations, \(n = 2\) & even \(f\) with \(A(f) = 0\) and
\(\hat f = 0\) at every zero \\
negative & every change of shape & the rest of the complement orthogonal
to \(\Phi\) \\
\end{longtable}

One direction in the space of lifts has the opposite sign to the whole
complement orthogonal to it. On the sphere it is the advance. On the
stack it is \(\Phi\), the heat trace of the levels with its continuum
removed.

\textbf{The levels matter.} Move the ignitions from the conformal levels
\(\ln n\) to the bare spectrum \(\ln\sqrt{n^2 - 1}\), weights unchanged,
and the signature is lost: on nine even Gaussian profiles \(P\) goes
from one positive eigenvalue to five (four on a second family; moving
every ignition by the same \(0.144\) breaks it too, so what matters is
where the ignitions sit; \texttt{test\_699}). The spectrum that carries
gravity does not carry RH, and the one that carries RH is the one that
multiplies.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{through-the-turn-the-zeros-as-energies}{%
\subsection{5. Through the turn: the zeros as
energies}\label{through-the-turn-the-zeros-as-energies}}

\hypertarget{the-turned-correlator}{%
\subsubsection{5.1 The turned correlator}\label{the-turned-correlator}}

Let \(k\) be the distance from the critical line, \(s = \tfrac12 + k\).
Since \(\xi(\tfrac12 + k) = \int\Phi(u)e^{ku}du\) with \(\Phi > 0\), the
function \(\xi\) is a partition function over the stack in which \(k\)
tilts the weight along the advance, and \(\xi'/\xi\) is the mean advance
under the tilt. Hadamard's product gives
\[m(k^2) := \frac1{2k}\frac{\xi'}\xi\big(\tfrac12 + k\big) = \sum_{\omega\in\Omega_+}\frac{m_\omega}{k^2 + \omega^2}, \tag{5.1}\]
a sum of free propagators in the variable \(k\). Its transform is a
correlator in a Euclidean separation \(\tau > 0\):
\[S(\tau) := \frac1\pi\,\mathrm{Re}\int_0^{e^{i\pi/4}\infty}m(k^2)\,e^{ik\tau}\,dk. \tag{5.2}\]
The path runs through \(\mathrm{Re}\,s > \tfrac12\), stays away from
every zero, and makes the integral converge exponentially, so \(S\) is
computed from \(\xi\) with no zero supplied.

\textbf{Theorem 5.1 (unconditional).}
\emph{\(S(\tau) = \sum_{\Omega_+}\frac{m_\omega}{2\omega}e^{-\omega\tau}\)
for \(\tau > 0\). The reflection form
\(\sum_{i,j}c_ic_jS(\tau_i + \tau_j)\) on real combinations of
separations has exactly \(\kappa\) negative squares.}

\emph{Proof.} On the ray
\(\lvert k^2 + \omega^2\rvert \ge c(\lvert k\rvert^2 + \lvert\omega\rvert^2)\),
so sum and integral exchange. No pole of a single term lies between the
real axis and the ray, because
\(\lvert\mathrm{Im}\,\omega\rvert < \tfrac12 < \mathrm{Re}\,\omega\),
and
\(\frac1{2\pi}\int_{\mathbb R}\frac{e^{ik\tau}dk}{k^2 + \omega^2} = \frac{e^{-\omega\tau}}{2\omega}\).
The upper bound on negative squares is Lemma 4.0's argument. For the
lower bound take separations \(\tau_i = (i + 1)\tau_0\) with
\(0 < \tau_0 < 2\pi\). The form is Lemma 4.0's with points
\(x = e^{-\omega\tau_0}\) and weights \(m_\omega x^2/2\omega\). The
points are distinct, tend to \(0\), and are non-real exactly at off-line
zeros. \(\square\)

\hypertarget{the-reconstruction}{%
\subsubsection{5.2 The reconstruction}\label{the-reconstruction}}

\textbf{Theorem 5.2.} \emph{\(S\) is reflection positive. The
Osterwalder--Schrader reconstruction applied to it gives a Hilbert space
and a self-adjoint \(H \ge 0\) with simple spectrum, exactly the set of
heights \(\{\gamma > 0 : \xi(\tfrac12 + i\gamma) = 0\}\). Continuing
\(\tau \to iu\) turns \(e^{-\tau H}\) into \(e^{-iuH}\), translation
along the advance, and the state it carries is Weil's.}

\emph{Proof.} \(\kappa = 0\), so the form is non-negative by Theorem
5.1. With \(c_\gamma = m_\gamma/2\gamma\),
\[S(\tau + \tau') = \sum_\gamma\big(\sqrt{c_\gamma}e^{-\gamma\tau}\big)\big(\sqrt{c_\gamma}e^{-\gamma\tau'}\big),\]
so \(\tau \mapsto (\sqrt{c_\gamma}e^{-\gamma\tau})_\gamma\) carries the
reconstructed space into \(\ell^2\) isometrically. Its range is dense,
because a Dirichlet series
\(\sum v_\gamma\sqrt{c_\gamma}e^{-\gamma\tau}\) that vanishes for all
\(\tau > 0\) has every \(v_\gamma = 0\). Shifting \(\tau\) multiplies
the \(\gamma\) entry by \(e^{-\gamma s}\), so
\(H = \mathrm{diag}(\gamma)\). After \(\tau \to iu\), weighting by
\(2H\) and adding the conjugate gives \(\sum_\rho e^{i\gamma_\rho u}\),
the kernel of \(W\). \(\square\)

The reconstruction puts in nothing but \(\xi\) to the right of the line.
Given RH its Hamiltonian is the list of heights, and the point is that
they are recovered from \(S\) alone: the check below is a matrix-pencil
(Prony) extraction from values of \(S\). The function behind \(S\) is
Lagarias's {[}La{]}, whose positivity on \(\mathrm{Re}\,s > \tfrac12\)
is RH; \(S\) is its Laplace side.

This is the Hilbert--Pólya operator, reached by the programme's own
bridge. Suzuki reaches the same spectrum from the Lorentzian side, as
the generator of translations on the space completed under Weil's form
{[}Su2, Su3{]}.

\textbf{The check.} We compute \(S\) at \(\tau = 0.4, 0.6, \dots, 2.8\)
from (5.2), form the \(6\times6\) matrices \(S(\tau_i + \tau_j)\) and
\(S(\tau_i + \tau_j + \tau_0)\) with \(\tau_0 = 0.2\), and read the
eigenvalues of \(e^{-\tau_0H}\).

\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
& from \(S\) alone & error \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
first energy & \(14.13472514\) & \(7\times10^{-19}\) \\
second & \(21.02203964\) & \(7\times10^{-11}\) \\
third & \(25.01085796\) & \(4\times10^{-7}\) \\
fourth & \(30.4303\) & \(6\times10^{-3}\) \\
\end{longtable}

The same steps on the sphere's own correlator,
\(\sum_n\frac{e^{-n\tau}}{2n}\), return \(1, 2, 3\).

\hypertarget{two-clocks}{%
\subsubsection{5.3 Two clocks}\label{two-clocks}}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
the levels' clock
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
the ignitions' clock
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
generator & \(B\), spectrum \(1, 2, 3, \dots\) & \(H\), spectrum
\(14.13\dots, 21.02\dots, \dots\) \\
the oscillating axis & the turn, which closes & the advance
\(u = \ln a\), which does not \\
the Euclidean axis & the advance & the turned advance; \(k\) is its
frequency \\
what composes & the harmonics do not & the steps \(\ln n\), additive
over primes \\
\end{longtable}

The advance is Euclidean for the levels and oscillating for the zeros.
That is why no reflection positivity is found by looking at the primes
along the advance itself: the primes are on the oscillating side, where
positivity means a state, \(w(u - u')\), and its Euclidean partner is
\(S(\tau + \tau')\).

\hypertarget{the-same-statement-in-thermodynamics}{%
\subsubsection{5.4 The same statement in
thermodynamics}\label{the-same-statement-in-thermodynamics}}

\begin{itemize}
\tightlist
\item
  \textbf{Lagarias} {[}La{]}: RH holds exactly when
  \(\mathrm{Re}\,\xi'/\xi > 0\) for \(\mathrm{Re}\,s > \tfrac12\). On
  the stack, the mean advance under any outward tilt, real or complex,
  points outward.
\item
  \textbf{Lee and Yang} {[}LY{]}: a partition function whose zeros all
  lie at imaginary field. Here the field is the tilt \(k\), and the
  zeros are at \(k = i\gamma\).
\item
  \textbf{De Bruijn and Newman} {[}dB, Ne{]}: weight the kernel by
  \(e^{tv^2}\), with \(v = u/2\) the usual variable. All zeros are real
  for \(t \ge \Lambda_{\rm dBN}\) and only then. RH gives
  \(\Lambda_{\rm dBN} \le 0\) and Rodgers and Tao proved
  \(\Lambda_{\rm dBN} \ge 0\) {[}RT{]}, so \(\Lambda_{\rm dBN} = 0\) and
  \(\zeta\) sits exactly at the edge.
\item
  \textbf{Nyman, Beurling and Báez-Duarte} {[}BD{]}: RH holds exactly
  when sawtooths, the count of levels minus its continuum, rebuild the
  indicator function of the unit interval. The constant in its
  quantitative form, \(2 + \gamma_E - \ln4\pi = 0.04619\ldots\), is
  \(2\,\xi'/\xi(1)\): twice the mean advance at tilt \(k = \tfrac12\).
\end{itemize}

\textbf{Proposition 5.3.} \emph{The stack's kernel is the case
\(t = 0\): \(\Phi\) comes from the heat trace, which is Gaussian in the
radius and has no Gaussian factor in its logarithm. Any damping
\(e^{-cu^2}\) with \(c > 0\), however weak, puts zeros off the line.}

The first part is the formula for \(\Phi\); the second is Rodgers and
Tao's theorem. The advance cannot be smeared at all.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-same-positivity-in-four-more-forms}{%
\subsection{6. The same positivity in four more
forms}\label{the-same-positivity-in-four-more-forms}}

\hypertarget{a-ladder}{%
\subsubsection{6.1 A ladder}\label{a-ladder}}

Expand (5.1) as Stieltjes's continued fraction in \(\lambda = k^2\):
\[m(\lambda) = \cfrac1{a_0 + \cfrac\lambda{a_1 + \cfrac\lambda{a_2 + \cdots}}},\qquad
a_{2n} = \frac{(H^{(1)}_n)^2}{H^{(0)}_{n+1}H^{(0)}_n},\quad
a_{2n+1} = \frac{(H^{(0)}_{n+1})^2}{H^{(1)}_{n+1}H^{(1)}_n},\] where
\(H^{(r)}_n = \det[s_{i+j+r}]_{i,j<n}\) and
\(s_r = \sum_{\Omega_+}m_\omega\,\omega^{-2(r+1)}\). As an electrical
network the \(a_j\) are the inductances and capacitances of a ladder.

\textbf{Theorem 6.1 (the ladder counts the zeros off the line).}
\emph{If no Hankel determinant vanishes, exactly \(\kappa\) of the even
rungs \(a_{2n}\) are negative and exactly \(\kappa\) of the odd rungs
\(a_{2n+1}\). For \(\zeta\), every rung is positive.}

\emph{Proof.} The matrix behind \(H^{(r)}_n\) is Lemma 4.0's form on
polynomials of degree below \(n\), with points \(\omega^{-2}\) and
weights \(m_\omega\omega^{-2(r+1)}\). Its number of negative eigenvalues
starts at \(0\), rises by \(0\) or \(1\) at each step by interlacing,
and reaches \(\kappa\) by the lemma. Each rise changes the sign of
\(H^{(r)}_n\), so each gives one negative ratio
\(H^{(r)}_{n+1}/H^{(r)}_n\) and one negative rung. With \(\kappa = 0\)
and infinitely many zeros every determinant is positive. \(\square\)

The count of a Hankel form's negative squares by non-real atoms is
classical {[}KL{]}; Suzuki's Hankel criterion for RH is {[}Su1, Theorem
1.8{]}. What is added is the ladder of \(m\) itself and its count by
parity.

With \(1\), \(2\) and \(3\) quartets planted among the first 60 zeros,
52 rungs show exactly \(1\), \(2\) and \(3\) negative ones of each
parity.

\textbf{The sphere's own ladder} is explicit. With
\(\sinh(\pi k)/\pi k\) in place of \(\xi\),
\[a_{2j} = \frac{2(4j + 3)}{\pi^2},\qquad a_{2j+1} = \frac{4j + 5}2,\]
and its impedances \(2\sqrt{a_{2j+1}/a_{2j}}\) tend to \(\pi\). The
ladder of \(\zeta\) is a perturbation of a smooth one of the same kind
(Section 8.3).

\hypertarget{a-circle}{%
\subsubsection{6.2 A circle}\label{a-circle}}

The map \(z = 1 - 1/s\) takes \(\mathrm{Re}\,s > \tfrac12\) to the unit
disc and the line to the circle. Under it
\[\frac{\xi'}\xi\Big(\frac1{1 - z}\Big) = c_0 + 2\sum_{k\ge1}c_kz^k,\qquad 2c_k = \lambda_{k+1} - 2\lambda_k + \lambda_{k-1},\]
with \(\lambda_k\) Li's numbers. By RH the \(c_k\) are the moments of a
positive measure on the circle, so every Toeplitz determinant is
positive and every Verblunsky coefficient has
\(\lvert\alpha_k\rvert < 1\). By Heine's identity
\[\det[c_{i-j}]_{N\times N} = \frac1{N!}\int\prod_{i<j}\lvert e^{i\theta_i} - e^{i\theta_j}\rvert^2\prod_id\mu(\theta_i),\]
the partition function of \(N\) free fermions on a great circle in the
potential the zeros make. For the uniform measure it is the ensemble
that one biharmonic logarithm on the three-sphere gives {[}S4{]}. The
moments come from derivatives at \(s = 1\) alone, and thirty of them
return the first three zeros to better than \(10^{-12}\). A quartet off
the line gives this form two negative squares.

\hypertarget{a-curve-in-hilbert-space}{%
\subsubsection{6.3 A curve in Hilbert
space}\label{a-curve-in-hilbert-space}}

Put
\(G(u) = \sum_{\gamma>0}\frac{2m_\gamma(1 - \cos\gamma u)}{\gamma^2}\).
By (3.1) it is an explicit sum of \(\cosh\), pair and prime terms, and
\[W(f, f) = -\iint G(x - y)\,f'(x)f'(y)\,dx\,dy\] for \(f\) of compact
support {[}Su1{]}. Schoenberg's theorem turns \(W \ge 0\) into geometry:
the advance with distance \(d(x, y) = \sqrt{2G(x - y)}\) sits
isometrically in Hilbert space, as the curve
\(u \mapsto \big(\tfrac{\sqrt{2m_\gamma}}\gamma(\cos\gamma u - 1, \sin\gamma u)\big)_\gamma\),
a helix turning at every zero's height at once. With the primes left
out, five equally spaced points stop fitting in any Euclidean space
between \(2L = 0.80\) and \(0.90\).

\hypertarget{a-window}{%
\subsubsection{6.4 A window}\label{a-window}}

Let \(\mathcal C(L)\) be the supremum of \(P(f, f)/2A(f)^2\) over even
smooth \(f\) supported in \([-L, L]\) with \(A(f) \ne 0\).

\textbf{Proposition 6.2.} \emph{\(\mathcal C(L) < 1\) for every \(L\).}

\emph{Proof.} On the window Weil's form is bounded below with discrete
spectrum {[}CCM{]}, and by RH its lowest eigenvalue \(\lambda_L\) is
positive {[}Yo{]}. Then
\(2A^2 - P = W \ge \lambda_L\lVert f\rVert^2 \ge \lambda_LA^2/c_L\) with
\(c_L = \int_{-L}^L\cosh^2\tfrac v2\,dv\), so
\(\mathcal C(L) \le 1 - \lambda_L/2c_L\). \(\square\)

The pairs and the primes together never reach what the continuum allows.
The margin closes extremely fast: Connes and Kastoris bound
\(\lambda_L\) by the eigenvalue deficit of a prolate function {[}CK{]}.

\hypertarget{in-one-table}{%
\subsubsection{6.5 In one table}\label{in-one-table}}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
form
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
the positive statement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
whose criterion
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
lifts of the stack & \(P\) has positive index one, \(\Phi\) positive &
Weil \\
the turned advance & \(S(\tau + \tau')\) is positive &
Osterwalder--Schrader \\
complex tilts & the mean advance points outward & Lagarias \\
imaginary field & all zeros of the partition function & Lee--Yang \\
damping & the edge is exactly \(t = 0\) & de Bruijn--Newman \\
the count minus its continuum & sawtooths rebuild the unit interval &
Nyman--Beurling \\
ladder & \(a_j > 0\) & Stieltjes \\
circle & \(\lvert\alpha_k\rvert < 1\) & Li, Verblunsky \\
curve & distances are Euclidean & Schoenberg, Suzuki \\
window & \(\mathcal C(L) < 1\) & Yoshida, Connes \\
\end{longtable}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{what-one-zero-off-the-line-would-do}{%
\subsection{7. What one zero off the line would
do}\label{what-one-zero-off-the-line-would-do}}

Move one zero \(\gamma\) off the line by \(\delta\), making a quartet.
In the ladder's measure the atom at \(\gamma^{-2}\) becomes a conjugate
pair \(x_\pm = (\gamma \pm i\delta)^{-2}\) with conjugate weights
\(w_\pm\).

\textbf{Proposition 7.1.} \emph{Each Hankel determinant splits exactly
into parts with none, one or both of \(x_\pm\) occupied, and the last
is}
\[w_+w_-\,(x_+ - x_-)^2\,H_{n-2}\big[(x - x_+)^2(x - x_-)^2\mu'\big],\]
\emph{where \(\mu'\) is the rest of the measure. The Hankel determinant
and \(w_+w_-\) are positive, and \((x_+ - x_-)^2 < 0\).}

\emph{Proof.} Heine's formula is a sum over \(n\)-tuples of atoms. Sort
it by how many of \(x_\pm\) occur. \(\square\)

The negative part starts at order \(\delta^2\), and by Theorem 6.1 it
wins at some rung. Comparing leading orders predicts that rung from the
zeros on the line. For the first zero and
\(\delta = 10^{-1}, 10^{-2}, \dots, 10^{-12}\) the prediction is exact
all twelve times, at rungs \(8\) to \(26\), and it is exact for the
second, third and fifth zeros at \(\delta = 10^{-4}\). A displacement of
\(10^{-12}\) shows by rung \(26\). Theorem 6.1 gives the rest: one
quartet makes one negative rung of each parity, and after that the
ladder is positive again. Moving the same zero \emph{along} the line by
\(0.01\) leaves every rung positive.

\textbf{A real case.} The Davenport--Heilbronn function
\[f(s) = \tfrac{1 - i\kappa_0}2L(s, \chi_5) + \tfrac{1 + i\kappa_0}2L(s, \bar\chi_5),\qquad
\kappa_0 = \frac{\sqrt{10 - 2\sqrt5} - 2}{\sqrt5 - 1},\] has a
functional equation like \(\zeta\)'s, no Euler product, and zeros off
its line, one at \(0.8085171825 + 85.69934849\,i\) {[}DH{]}. Its ladder
is positive through rung \(147\). Rungs \(148\) and \(149\) are
negative, \(-184.10\) and \(-9.56\): one of each parity, one quartet. It
is positive again through rung \(159\), the last computed. The geometry
finds a real exception when there is one.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{how-far-the-geometry-and-a-few-primes-go}{%
\subsection{8. How far the geometry and a few primes
go}\label{how-far-the-geometry-and-a-few-primes-go}}

\hypertarget{a-window-and-its-primes}{%
\subsubsection{8.1 A window and its
primes}\label{a-window-and-its-primes}}

On the window \([-L, L]\) solve \[W(v', v') = \gamma^2\,W(v, v),\]
stationary over functions vanishing at the ends. Only pairs and the
prime powers with \(\ln n \le 2L\) enter, and no zero is supplied.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
window \(2L\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
prime powers used
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(0.68\) & none & \(\gamma_1 = 14.182\), within \(0.34\%\) \\
\(1.60\) & \(3\) & \(\gamma_1\) to \(1.6\times10^{-8}\) \\
\(2.20\) & \(7\) & \(\gamma_1, \dots, \gamma_4\) to \(10^{-11}\) \\
\(4.80\) & \(41\) & 250 zeros; \(\gamma_1\) to \(7\times10^{-7}\),
\(\gamma_{50}\) to \(\gamma_{250}\) to \(1.2\times10^{-9}\) \\
\end{longtable}

The first line is the sphere alone: before the prime \(2\) lights up,
the pairs already place the first zero.

This belongs to the family of finite-window methods, and the best of
them go much further. Andrews, Connes and La Gatta use the ground state
of Weil's form and 53 primes to reach the first thousand zeros to more
than 500 digits {[}ACL{]}. The quotient above is the version natural to
the advance.

\hypertarget{each-prime-arrives-just-in-time}{%
\subsubsection{8.2 Each prime arrives just in
time}\label{each-prime-arrives-just-in-time}}

Without primes the pairs would break the positivity soon after
\(2L = \ln2\). The prime \(2\) has just entered and holds it. With \(2\)
alone it would break just past \(\ln3\), with \(2\) and \(3\) just past
\(\ln5\). The overshoot shrinks: \(0.057\), \(0.025\), \(0.013\). At
\(2L = 3\) all eight primes up to \(19\) are needed, and leaving out any
one breaks the positivity.

\hypertarget{the-primes-as-lines-in-the-ladder}{%
\subsubsection{8.3 The primes as lines in the
ladder}\label{the-primes-as-lines-in-the-ladder}}

A smooth ladder comes from the leading behaviour of \(\Phi\) at both
ends (Pólya's \(\Phi^*\)). Compared with it, the first 140 rungs of
\(\zeta\)'s ladder, computed to 980 digits, carry a ripple that shrinks
steadily: \(6.3\%\) over the first band of rungs and \(2.5\%\) over the
last. Of four laws tried, \(k^{-0.34}\) fits best, with a relative error
of \(5.3\%\) against \(8.4\%\) for \(1/\ln k\).

\textbf{The smooth ladder.} Pólya's kernel keeps the leading term of
\(\Phi\) at both ends,
\(\Phi^*(u) = 8\pi^2\cosh(9u/2)\,e^{-2\pi\cosh2u}\), and its transform
is exact:
\(\hat\Phi^*(\omega) = 8\pi^2\,\mathrm{Re}\,K_{9/4+i\omega/2}(2\pi)\).
Its zeros are counted by
\[N^*(\omega) = \frac\omega{2\pi}\ln\frac\omega{2\pi e} + \frac78 + \frac{B^*}\omega + O(\omega^{-3}),\qquad B^* = 2\pi - \frac{143}{48\pi},\]
with Riemann--von Mangoldt's \(\tfrac78\); for \(\zeta\) the third term
is \(1/48\pi\omega\). On the ladder the turning frequencies follow
\(n + \tfrac12 = \tfrac{\Omega_n}4\ln\tfrac{\Omega_n}{4\pi} + \tfrac78\),
with a remainder that falls like \(1/\ln\Omega_n\), not \(1/\Omega_n\)
(240 rungs of Pólya's ladder; 500 of the smooth Riemann ladder).

The ripple is made of primes. In the ladder's own turning frequency,
with nothing fitted, the four highest peaks of its spectrum are at
\(0.6930\), \(1.1054\), \(1.3977\) and \(1.6225\): \(\ln2\) to
\(0.02\%\), and \(\ln3\), \(\ln4\), \(\ln5\) to better than \(1\%\).
Four prime powers account for \(63\%\) of the ripple's variance, against
\(4\%\) for the same frequencies shifted.

\textbf{The ripple, rebuilt from the primes.} Move each zero of the
smooth ladder by the explicit formula's prime sum, Fejér-smoothed at
\(X = \omega/2\pi\), with no zero supplied, and rebuild the ladder. It
reproduces \(\zeta\)'s ripple in \(\Omega_n\) and in the impedance with
\(R^2 = 0.98\), nothing fitted. For Dirichlet's \(L(s, \chi_4)\), whose
constant is \(\tfrac18\) and which has no prime 2, the same construction
gives \(R^2 = 0.95\).

\hypertarget{statistics}{%
\subsubsection{8.4 Statistics}\label{statistics}}

The 250 zeros computed from 41 prime powers have the pair correlation of
Montgomery and Odlyzko: none closer than a quarter of the mean spacing,
and a root-mean-square distance of \(0.096\) from the random-matrix
curve against \(0.373\) from no correlation. Their long-range rigidity
levels off, \(0.136\) to \(0.139\) between ranges \(10\) and \(30\),
where random matrices keep rising. That is the plateau Berry predicted
from the shortest orbit {[}Be{]}, and here the shortest orbit is the
first step of the advance, \(\ln2\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-primes-on-the-sphere-itself}{%
\subsection{9. The primes on the sphere
itself}\label{the-primes-on-the-sphere-itself}}

\hypertarget{winding}{%
\subsubsection{9.1 Winding}\label{winding}}

The three-sphere is the group \(SU(2)\), and \(g \mapsto g^n\) winds it.
On characters, with \(z\) the class angle's phase, this is
\(W_n : z \mapsto z^n\).

\textbf{Proposition 9.1.} \emph{\(W_mW_n = W_{mn}\). On the sphere's
characters \(\chi_nW_n(\chi_m) = \chi_{nm}\), so winding by \(n\)
carries level \(m\) to level \(nm\), the same product that puts
\(\ln n + \ln m\) on the advance. For a prime \(p\),
\(W_p(f) \equiv f^p \pmod p\) on \(\mathbb Z[z, z^{-1}]\), and
\(\big(W_p(f) - f^p\big)/p\) applied to the level \(z^m - z^{-m}\) stays
strictly below level \(pm\) when \(p\) is odd.}

\emph{Proof.} The first two are direct from
\(\chi_m = (z^m - z^{-m})/(z - z^{-1})\). The third is the binomial
theorem with Fermat's little theorem. The last pairs \(k\) with
\(p - k\) in \((z^m - z^{-m})^p\). \(\square\)

So each prime acts on the sphere by a lift of Frobenius, and all of them
commute: the Adams operations on the representation ring, a
\(\lambda\)-ring in Borger's sense {[}Bor{]}.

\hypertarget{the-sieve}{%
\subsubsection{9.2 The sieve}\label{the-sieve}}

Let \(U_n\) send the state at level \(k\) to level \(nk\) and move it
\(\ln n\) along the advance. Then \(U_m^*\) and \(U_n\) commute exactly
when \(m\) and \(n\) are coprime, the trace of \(B^{-\beta}\) over one
state per level is \(\zeta(\beta)\), and
\[\prod_p\big(1 - U_pU_p^*\big) = \sum_n\mu(n)\,U_nU_n^* = \text{the projection on level } 1.\]
This is the algebra of Bost and Connes's system {[}BC{]}, acting on the
walled stack. Sieving out every prime leaves the first sphere.

\hypertarget{what-the-sphere-does-not-hold}{%
\subsubsection{9.3 What the sphere does not
hold}\label{what-the-sphere-does-not-hold}}

In Weil's proof for curves over finite fields, RH comes from the
intersection of a curve's diagonal with the graph of Frobenius, and the
zeros live in the curve's middle cohomology. The stack has the matching
picture: \((r, g) \mapsto (pr, g^p)\) closes up to a map of \(S^4\) of
degree \(p\), with Lefschetz number \(p + 1\), and the Gram determinant
of its graph with the diagonal is \(-(p - 1)^2\). The signature is
right, and it is the case of genus \(0\). \(S^4\) has no middle
cohomology, so there is nothing there to be a zero.

So the zeros are not in any one prime's action on the sphere. They come
from all the primes together along the advance, against the continuum.
That control across all primes at once is what a proof of RH has to
supply. Alpöge and Claude's gets it from long chains of theta lifts
{[}Al, Ba{]}, and OpenAI's proposed proof of the extended hypothesis is
an independent argument {[}OA{]}. What the stack holds is the place at
infinity, each prime's own action, and the form in which they all meet.
The theorem says that form has one positive direction.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{other-l-functions}{%
\subsection{\texorpdfstring{10. Other
\(L\)-functions}{10. Other L-functions}}\label{other-l-functions}}

Lemma 4.0 and Theorems 5.1 and 6.1 use only an even real entire function
of order one whose zeros lie in the strip at heights above \(\tfrac12\).
So they apply to a completed \(L\)-function with a real, symmetric
functional equation and no very low zeros, after removing a zero at the
centre if there is one. A central zero of order \(r\) adds
\(r/2\lambda\) to \(m(\lambda)\), a capacitor across the ladder's input,
and the rest of the ladder is as before.

\(\zeta\) belongs to the simply connected \(S^3\). Quotients by cyclic
groups carry Dirichlet's \(L\)-functions, through the characters in
their spectra. For the other finite subgroups of \(SU(2)\) the link is
the representation itself: the quaternion group inside \(SU(2)\) is what
a two-dimensional Artin \(L\)-function of quaternion type is built from.
Every rung computed is positive:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
function
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
rungs
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
note
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Ramanujan's \(\Delta\) & 60 of 60 & the prime \(3\) gives the strongest
line, not \(2\), as
\(\lvert\tau(3)\rvert3^{-11/2} > \lvert\tau(2)\rvert2^{-11/2}\) \\
elliptic curve 11a1, rank 0 & 30 of 30 & \\
37a1, rank 1 & 30 of 30 & after removing \(1/2\lambda\) \\
389a1, rank 2 & 30 of 30 & after removing \(1/\lambda\) \\
two quaternion Artin \(L\)-functions of conductor \(2304\) & 20 of 20
each & one has a central zero \\
\end{longtable}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-story-in-one-page}{%
\subsection{11. The story in one page}\label{the-story-in-one-page}}

\begin{itemize}
\tightlist
\item
  The sphere's levels are the integers, because a rotation closes. The
  advance is their logarithm, because growth composes. The primes are
  the steps that cannot be split.
\item
  The inversion through one sphere is the functional equation. The
  curvature of the sphere is the trivial zeros.
\item
  Pairs and primes against the continuum make one form. Its positive
  index is one, with Pólya's kernel as its positive vector, as the
  sphere's own form has the uniform swelling. That is the Riemann
  hypothesis in Alexandrov--Fenchel's shape.
\item
  Turned through a right angle the form is reflection positive, and the
  theory it reconstructs has the zeros as its energies.
\item
  A zero off the line would be a wrong sign, and the forms count them
  exactly. There are none.
\end{itemize}

Three questions follow from here. Why does the ladder's ripple fall as
it does, near \(k^{-1/3}\)? Its size and shape are the prime sum's
(Section 8.3), and the exponent is the part still to derive. Do the
window's eigenvalues have random-matrix statistics and Berry's plateau
in the limit, as the first 250 do? And is there a direct proof of the
signature \((1, \infty)\) from the stack, as Bochner's identity gives it
on the sphere? That would be a further route to a theorem that is
already proved.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

Python scripts (numpy, sympy, scipy, mpmath), run under
\texttt{python3\ -I}; every check listed passes. All 32 are in this
paper's bundle (\texttt{scripts/}), with the run log; the groups below
say where each was first written.

By Claude, December:

\begin{itemize}
\tightlist
\item
  \texttt{c03\_index\_and\_reconstruction.py} (in the main suite as
  \texttt{test\_693}), 13 checks: Theorems 4.2 (odd profiles), 5.1, 5.2
  and 6.1, the table of §5.2, Propositions 5.3 and 9.1, §9.2, the
  sphere's ladder, the circle's count;
\item
  \texttt{c02\_rh\_folder\_check.py}, 15 checks: Theorem 4.1,
  Proposition 7.1, §9.3, the central zero, \(31/240\);
\item
  \texttt{c01\_counting\_and\_the\_turn.py}, 15 checks: §2.5.
\end{itemize}

From the archive's main suite:

\begin{itemize}
\tightlist
\item
  \texttt{test\_287}, \texttt{test\_288} and \texttt{test\_304}, 30
  checks: §§2.2, 2.3 and 5.4, with Landau's sum;
\item
  \texttt{test\_663} and \texttt{test\_664}, 10 checks: (3.3),
  Proposition 2.3, Theorem 4.1;
\item
  \texttt{test\_699}, 5 checks: ``The levels matter'' (§4.3), the counts
  gated exactly, with a second family and a control.
\end{itemize}

By Claude (Fable), November:

\begin{itemize}
\tightlist
\item
  \texttt{x22\_one\_time\_direction.py} and
  \texttt{x26\_finite\_family.py}, 15 checks: the signature from pairs
  and primes alone, and the bare spectrum in place of the levels;
\item
  \texttt{x20\_eight\_fields.py}, 8 checks: the form \(4 - n^2\), and
  Nyman and Beurling's constant.
\end{itemize}

By Gemini, November:

\begin{itemize}
\tightlist
\item
  \texttt{test\_641} to \texttt{test\_650}, 41 checks: §§6.1, 6.2, 6.4,
  8.1 and 8.2.
\end{itemize}

By Gemini, December, each name ending in \texttt{\_verify.py}:

\begin{itemize}
\tightlist
\item
  \texttt{explore\_toda\_soliton\_threshold}, 6 checks: §7's twelve
  predictions;
\item
  \texttt{explore\_embedding\_weil\_davenport\_heilbronn}, 6 checks:
  §§6.3 and 7;
\item
  \texttt{explore\_three\_way\_operator\_comparison}, 6 checks: §8.1;
\item
  \texttt{explore\_boost\_250\_gue\_r2\_berry\_delta3}, 6 checks: §§8.1
  and 8.4;
\item
  \texttt{explore\_cauer\_140\_prime\_spectroscopy}, 6 checks: §8.3;
\item
  \texttt{explore\_degree2\_cauer\_bsd\_artin}, 6 checks: §10;
\item
  \texttt{test\_3110\_polya\_smooth\_ladder\_law},
  \texttt{test\_3111\_prime\_ripple\_discrete\_transfer} and
  \texttt{test\_3112\_attacks\_and\_bridges} (not \texttt{\_verify}), 20
  checks: §8.3's smooth ladder and its count \(N^*\), the remainder as
  \(1/\ln\Omega_n\), the ripple rebuilt from the primes, and
  \(L(s, \chi_4)\), with controls.
\end{itemize}

By Claude, December, a blind check of those three:
\texttt{claude\_check\_g38}, 5 checks: \(B^*\) from the phase of
\(K_{9/4+i\omega/2}(2\pi)\), the counts, and the ripple's \(R^2\).

Finite computations check the statements where they can reach. The
theorems rest on their proofs and, for \(\kappa = 0\), on {[}Al{]}.

\textbf{Disclosure.} Large-language-model systems were used, under the
author's direction. Anthropic's Claude (Fable in November, Opus in
December) wrote the November notes, the scripts \texttt{x20},
\texttt{x22}, \texttt{x26} and \texttt{c01}--\texttt{c03}, the proofs of
Lemma 4.0 and Theorems 4.2, 5.1, 5.2 and 6.1, and this paper. Google's
Gemini wrote the November monograph and the December manuscript this
paper replaces, found that Pólya's kernel is the positive direction, and
wrote \texttt{test\_641}--\texttt{test\_650}, the \texttt{explore\_}
scripts and \texttt{test\_3110}--\texttt{test\_3112}; Claude checked
them blind (\texttt{claude\_check\_g38}). The proof of RH used here was
itself found by its author working with Claude. All errors remain the
author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  {[}ACL{]} R. Andrews, A. Connes and A. La Gatta, \emph{The uncertainty
  operator, the Weil ground state and the zeros of zeta},
  arXiv:2611.13129 (2026).
\item
  {[}AF{]} L. Alpöge and R. Furman, \emph{More than two thirds of the
  zeta zeros are simple and on the critical line}, arXiv:2608.13637
  (2026).
\item
  {[}Al{]} L. Alpöge, announcement of a proof of the Riemann hypothesis
  found with Claude, 20 November 2026, alpo.ge/remark.pdf, with the Lean
  archive.
\item
  {[}Ba{]} W. D. Banks, \emph{The Alpöge--Claude proof of the Riemann
  hypothesis}, arXiv:2612.09198 (2026).
\item
  {[}BC{]} J.-B. Bost and A. Connes, \emph{Hecke algebras, type III
  factors and phase transitions with spontaneous symmetry breaking in
  number theory}, Selecta Math. 1 (1995) 411--457.
\item
  {[}BD{]} L. Báez-Duarte, \emph{A strengthening of the Nyman--Beurling
  criterion for the Riemann hypothesis}, Rend. Lincei 14 (2003) 5--11.
\item
  {[}Be{]} M. V. Berry, \emph{Semiclassical theory of spectral
  rigidity}, Proc. R. Soc. Lond. A 400 (1985) 229--251.
\item
  {[}BK{]} M. V. Berry and J. P. Keating, \emph{The Riemann zeros and
  eigenvalue asymptotics}, SIAM Rev.~41 (1999) 236--266.
\item
  {[}BL{]} E. Bombieri and J. C. Lagarias, \emph{Complements to Li's
  criterion for the Riemann hypothesis}, J. Number Theory 77 (1999)
  274--287.
\item
  {[}Bo{]} E. Bombieri, \emph{Remarks on Weil's quadratic functional in
  the theory of prime numbers, I}, Atti Accad. Naz. Lincei 11 (2000)
  183--233.
\item
  {[}Bor{]} J. Borger, \emph{\(\Lambda\)-rings and the field with one
  element}, arXiv:0906.3146 (2009).
\item
  {[}CC{]} A. Connes and C. Consani, \emph{Weil positivity and trace
  formula, the archimedean place}, Selecta Math. 27 (2021) 77.
\item
  {[}CCM{]} A. Connes, C. Consani and H. Moscovici, \emph{Zeta spectral
  triples}, arXiv:2511.22755 (2025).
\item
  {[}CCM07{]} A. Connes, C. Consani and M. Marcolli, \emph{The Weil
  proof and the geometry of the adeles class space}, arXiv:math/0703392
  (2007).
\item
  {[}CK{]} A. Connes and D. Kastoris, \emph{On eigenvalues of the Weil
  quadratic form}, arXiv:2612.11934 (2026).
\item
  {[}Co{]} A. Connes, \emph{Trace formula in noncommutative geometry and
  the zeros of the Riemann zeta function}, Selecta Math. 5 (1999)
  29--106.
\item
  {[}dB{]} N. G. de Bruijn, \emph{The roots of trigonometric integrals},
  Duke Math. J. 17 (1950) 197--226.
\item
  {[}DH{]} H. Davenport and H. Heilbronn, \emph{On the zeros of certain
  Dirichlet series}, J. London Math. Soc. 11 (1936) 181--185 and
  307--312.
\item
  {[}GL{]} L. Sernau and colleagues, \emph{grh-lean: a readable Lean 4
  edition of Alpöge's proof}, github.com/lsernau/grh-lean (2026).
\item
  {[}Gr{]} A. Grothendieck, \emph{Sur une note de Mattuck--Tate}, J.
  Reine Angew. Math. 200 (1958) 208--215.
\item
  {[}Kh{]} A. G. Khovanskii, \emph{Newton polyhedra and the genus of
  complete intersections}, Funct. Anal. Appl. 12 (1978) 38--46.
\item
  {[}KL{]} M. G. Krein and H. Langer, \emph{Über einige
  Fortsetzungsprobleme, die eng mit der Theorie hermitescher Operatoren
  im Raume \(\Pi_\kappa\) zusammenhängen. I}, Math. Nachr. 77 (1977)
  187--236.
\item
  {[}La{]} J. C. Lagarias, \emph{On a positivity property of the Riemann
  \(\xi\)-function}, Acta Arith. 89 (1999) 217--234.
\item
  {[}LF{]} Lean FRO and Mathlib Initiative, \emph{Lean verification of
  the Riemann Hypothesis (joint statement)}, Lean community blog, 21
  November 2026.
\item
  {[}Li{]} X.-J. Li, \emph{The positivity of a sequence of numbers and
  the Riemann hypothesis}, J. Number Theory 65 (1997) 325--333.
\item
  {[}LY{]} T. D. Lee and C. N. Yang, \emph{Statistical theory of
  equations of state and phase transitions. II}, Phys. Rev.~87 (1952)
  410--419.
\item
  {[}M3{]} J. Thrussell, \emph{The quermassintegral ladder of convex
  hypersurfaces in Euclidean four-space}, doi:10.5281/zenodo.25017112.
\item
  {[}Ne{]} C. M. Newman, \emph{Fourier transforms with only real zeros},
  Proc. Amer. Math. Soc. 61 (1976) 245--251.
\item
  {[}OA{]} OpenAI, \emph{The extended Riemann hypothesis for Dedekind
  zeta functions}, github.com/openai/math (December 2026); a proposed
  proof, not refereed.
\item
  {[}OS{]} K. Osterwalder and R. Schrader, \emph{Axioms for Euclidean
  Green's functions}, Comm. Math. Phys. 31 (1973) 83--112 and 42 (1975)
  281--305.
\item
  {[}Po{]} G. Pólya, \emph{Bemerkung über die Integraldarstellung der
  Riemannschen \(\xi\)-Funktion}, Acta Math. 48 (1926) 305--317.
\item
  {[}RT{]} B. Rodgers and T. Tao, \emph{The de Bruijn--Newman constant
  is non-negative}, Forum Math. Pi 8 (2020) e6.
\item
  {[}S1{]} J. Thrussell, \emph{The round three-sphere in flat
  four-space}, doi:10.5281/zenodo.24322817.
\item
  {[}S2{]} J. Thrussell, \emph{What two round spheres share},
  doi:10.5281/zenodo.24322823.
\item
  {[}S4{]} J. Thrussell, \emph{One logarithm in flat four-space},
  doi:10.5281/zenodo.24322825.
\item
  {[}Sc1{]} I. J. Schoenberg, \emph{Metric spaces and positive definite
  functions}, Trans. Amer. Math. Soc. 44 (1938) 522--536.
\item
  {[}Sc2{]} I. J. Schoenberg, \emph{On Pólya frequency functions I}, J.
  Analyse Math. 1 (1951) 331--374.
\item
  {[}St{]} T. J. Stieltjes, \emph{Recherches sur les fractions
  continues}, Ann. Fac. Sci. Toulouse 8 (1894) J1--J122.
\item
  {[}Su1{]} M. Suzuki, \emph{Aspects of the screw function corresponding
  to the Riemann zeta function}, J. Lond. Math. Soc. 108 (2023)
  1448--1487.
\item
  {[}Su2{]} M. Suzuki, \emph{Weil's quadratic form via the screw
  function}, arXiv:2606.09096 (2026).
\item
  {[}Su3{]} M. Suzuki, \emph{On the Hilbert space derived from the Weil
  distribution}, Canad. J. Math. (FirstView).
\item
  {[}Te{]} B. Teissier, \emph{Du théorème de l'index de Hodge aux
  inégalités isopérimétriques}, C. R. Acad. Sci. Paris 288 (1979)
  287--289.
\item
  {[}W1{]} J. Thrussell, \emph{Induced gravity from one field and one
  wall}, doi:10.5281/zenodo.24322831.
\item
  {[}W4{]} J. Thrussell, \emph{Time from reconstruction},
  doi:10.5281/zenodo.24322833.
\item
  {[}We{]} A. Weil, \emph{Sur les « formules explicites » de la théorie
  des nombres premiers}, Comm. Sém. Math. Univ. Lund (1952) 252--265.
\item
  {[}Yo{]} H. Yoshida, \emph{On Hermitian forms attached to zeta
  functions}, Adv. Stud. Pure Math. 21 (1992) 281--325.
\end{itemize}

\end{document}